\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Context-free outcome languages and periodicity in taking-and-breaking games},
 pdfauthor={Christopher D. Long},pdfsubject={MSC 2020 91A46, 68Q45, 03D25},pdfkeywords={Taking-and-breaking games, octal games, context-free languages, semilinear sets, Sprague-Grundy values}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\N}{\mathbb N}

\newcommand{\ce}{\Sigma^0_1}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\xs}{\bigoplus}
\newcommand{\PP}{\mathcal P}
\newcommand{\WW}{\mathcal W}
\newcommand{\opt}{\mathcal O}
\DeclareMathOperator{\mex}{mex}

\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{Context-free outcome languages and\\[2pt] periodicity in taking-and-breaking games}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{14 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
Consider an impartial normal-play game in which a move replaces a heap by smaller heaps without increasing the total number of tokens. If a pushdown automaton recognizes the losing positions on lists of at most four unary heaps, the Grundy sequence is ultimately periodic. The same holds for winning positions. In either case a finite automaton computes the Grundy value of every list. We prove that semilinearity of the four-heap losing relation forces the range of values to have density zero, which rules out infinite range under a linear growth bound. A second proof for octal games identifies the first appearances of powers of two. For losing positions alone, four heaps suffice for arbitrary sequences of values. We give a restricted splitting game in which three heaps do not suffice, and an algorithm to verify a proposed four-heap grammar for any finite octal game.
\end{abstract}

\section{Introduction}

A description of all losing positions in a game can be much shorter than a table of its Grundy values. How much information about the values is already present in positions with a few heaps? Two heaps test equality of values. If the range is finite, finitely many such tests recover the entire sequence. For an infinite range no finite list of representatives suffices. We show that a pushdown automaton already encounters an obstruction on four heaps.

A position is a finite list of heaps. A move replaces one positive heap by a finite list of strictly smaller positive heaps, possibly the empty list. The choices depend only on the size of that heap. Both players have the same moves, and the player unable to move loses. We assume finitely many options per heap. Size zero is an inert placeholder. Write $\N=\{0,1,\ldots\}$ and let $g(0)=0$. The value of a heap of size $n>0$ is
\[
 g(n)=\mex\left\{\xs_{i=1}^s g(a_i):(a_1,\ldots,a_s)\in\opt(n)\right\},
\]
where $\opt(n)$ is its set of replacements, $\mex$ denotes the least missing nonnegative integer and the empty exclusive or is zero. By the Sprague--Grundy theorem \cite[Sections~1--2]{Sie}, a list loses precisely when its values have bitwise exclusive or zero.

For $k\ge1$ define
\[
 R_k=\{(n_1,\ldots,n_k)\in\N^k:g(n_1)\xor\cdots\xor g(n_k)=0\}.
\]
Write $\PP_k$ for its language of words $ba^{n_1}b\cdots a^{n_k}b$ and $\WW_k$ for the other words of this format. We use all orders of the heaps. Write $\PP,\WW$ for the corresponding languages over lists of arbitrary length, including the empty list, encoded by $b$. A sequence is ultimately periodic if $g(n+p)=g(n)$ for some $p>0$ and all sufficiently large $n$.

\begin{theorem}\label{main}
Take $k=4$ if every replacement has total size at most the size of the original heap. Alternatively, take $k=d+2$ if every replacement has at most $d$ heaps, where $d\ge1$, with no restriction on their total size. In either case the following are equivalent.
\begin{enumerate}
\item The sequence $g$ is ultimately periodic.
\item A finite automaton with output computes the Grundy value of every list.
\item At least one of $\PP,\WW$ is context-free.
\item At least one of $\PP_k,\WW_k$ is context-free.
\item The relation $R_k$ is semilinear.
\end{enumerate}
\end{theorem}

A fixed number of slots with zeros allowed is interchangeable here with lists of at most that many positive heaps. Indeed one can restrict to a fixed pattern of empty slots and delete them, or insert them into a shorter list. These operations are finite-state transductions. There are only finitely many patterns. The zeros are useful, for instance to recover $R_2$ by slicing $R_k$.

In an octal game the bits $1,2,4$ of digit $k$ permit removing $k$ tokens and leaving respectively zero, one or two positive heaps, with every partition of the remaining tokens allowed. At $k=0$ only the split may be permitted. A hexadecimal game allows a third surviving heap by bit $8$, with the same strict decrease of each child. Thus four slots suffice for both octal and hexadecimal games. The equivalences allow infinitely many nonzero digits.

\begin{theorem}\label{four}
For any sequence $g:\N\to\N$ with $g(0)=0$, the language $\PP_4$ defined by exclusive or is context-free if and only if $g$ is ultimately periodic.
\end{theorem}

This result does not require a game recurrence. Theorems~\ref{main} and~\ref{four} have different strengths. Theorem~\ref{main} treats both outcomes and requires only a semilinear relation. Theorem~\ref{four} uses the order of four blocks in a context-free language. Section~\ref{sharpsec} shows that four is optimal for the class of games with at most two children when restrictions on splits are allowed.

\subsection{Prior work}

Waldmann \cite{W} related octal periodicity to regular languages of positions. We use the formulation in Duch\^ene, Marsault, Parreau and Rigo \cite[Theorems~3 and~18]{D}. In particular, regularity of the losing language on all lists already implies bounded values and regularity of every value language. A two-heap slice is central to that argument. Moore and Eppstein \cite[Theorem~3]{ME} used Parikh images to rule out context-free outcome languages for multihop Peg Duotaire. They obtain the three-block relation $i\xor j\xor k=0$ on positive integers by a finite-state transduction. Corollary~\ref{cofinite} extends this obstruction to arbitrary sequences omitting only finitely many values.

Liang \cite[Problems~3.1 and~5.2--5.4]{Li} asks about outcome automata, their possible extensions and ways to prove nonrecognizability. The bounded aperiodic octal game of Eggimann and Grigoruk \cite[Theorem~3.1]{EG} already gives a negative instance for finite automata by fixing one heap. The main issue for our converse is how to handle unbounded values without knowing any individual value sequence in advance. We use two classical results on context-free languages, Parikh's theorem \cite{Par} and the characterization of bounded context-free languages by Ginsburg and Spanier \cite{GS}.

\section{From a language to a relation}\label{bits}

A linear set in $\N^k$ consists of a base vector plus all nonnegative integer combinations of finitely many period vectors. A semilinear set is a finite union of linear sets. These are exactly the sets definable in Presburger arithmetic \cite[Theorem~1.3]{GS}. In one dimension they are the ultimately periodic sets. We will use quantification over heap sizes but will never require exclusive or itself to be Presburger definable.

\begin{lemma}\label{parikh}
If either $\PP_k$ or $\WW_k$ is context-free, then $R_k$ is semilinear. A grammar for either language gives an effective Presburger description of $R_k$.
\end{lemma}
\begin{proof}
Give the tokens in block $i$ their own letter $a_i$. This amounts to taking an inverse homomorphism sending every $a_i$ to $a$ and fixing $b$, then intersecting with $ba_1^*b\cdots a_k^*b$. Erase the delimiters. The Parikh image now records the ordered tuple of lengths, even when some entries are zero. By Parikh's theorem this image is effectively semilinear \cite{Par,EP}. If the input was the winning language, complement the resulting set in $\N^k$. This last operation is on Presburger sets.
\end{proof}

\begin{lemma}\label{finite}
If $g$ has finite range and $R_2$ is semilinear, then $g$ is ultimately periodic.
\end{lemma}
\begin{proof}
For each attained value choose one index $b$ attaining it. The slice $\{n:(n,b)\in R_2\}$ is precisely the fiber of that value. Take a common period and threshold for these finitely many unary sets.
\end{proof}

\para{Common implications in Theorem~\ref{main}}
A periodic tail lets a finite automaton count a run to a threshold and thereafter modulo a period. At each closing delimiter it adds the completed value by exclusive or, using finitely many bits. Thus (1) implies (2), giving regularity of both outcomes and hence (3). Restriction to $k$ slots gives (4), and Lemma~\ref{parikh} gives (5). Setting the last $k-2$ slots to zero gives a semilinear $R_2$. It remains to exclude infinite range.

\subsection{Detecting the first occurrence of a new bit}
For at most $d$ children, define the following set using only outcomes of sums.
\begin{equation}\label{defD}
 D=\{n>0:\ \nexists\,a_1,\ldots,a_{d+1}<n
             \text{ in }\N\text{ with }(n,a_1,\ldots,a_{d+1})\in R_{d+2}\}.
\end{equation}

\begin{lemma}\label{marker}
For each $j\ge0$ for which it exists, let $m_j$ be the least $n$ with $g(n)\ge2^j$. Then
\[
 g(m_j)=2^j,\qquad m_j^d\ge2^j,\qquad
 D=\{m_j:m_j\text{ exists}\}.
\]
\end{lemma}

\begin{proof}
All children of $m_j$ have values below $2^j$. Their exclusive or is below $2^j$ as well. Hence the mex at $m_j$ is at most $2^j$ and by definition it is at least $2^j$. This proves equality. In particular all $2^j$ smaller values occur among the options. Pad each replacement by zeros to $d$ entries. There are at most $m_j^d$ such tuples, proving the bound. No number of earlier heaps can set bit $j$, so $m_j\in D$.

Conversely, an index of value zero is excluded from $D$ by the all-zero witness. Given a positive value, choose $j$ so that $2^j\le g(n)<2^{j+1}$. Suppose $n>m_j$. At $m_j$ the mex rule supplies an option of value $g(n)-2^j$. Use the at most $d$ children of that option together with $m_j$ itself, padding by zeros if necessary. All these indices are below $n$, and
\[
                2^j\xor\big(g(n)-2^j\big)=g(n).
\]
This is the witness excluding $n$ from $D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for $k=d+2$]
Assume (5). Formula~\eqref{defD} defines $D$ in Presburger arithmetic. If $g$ were unbounded, all $m_j$ would exist. They are strictly increasing since $g(m_j)=2^j$. Lemma~\ref{marker} would make them the increasing enumeration of an infinite ultimately periodic set. Such an enumeration grows at most linearly, whereas $m_j\ge2^{j/d}$. Thus the range is finite. Fixing $d$ slots at zero gives a semilinear $R_2$, so Lemma~\ref{finite} proves (1).
\end{proof}

\section{Four slots from a growth bound}\label{growth}

Here we work with an arbitrary sequence $g:\N\to\N$, $g(0)=0$. Let $A$ be its range. The next lemma gives a restriction on repeated differences under exclusive or. We use the same modulus for every difference.

\begin{lemma}\label{thin}
Suppose $R_k$ is semilinear, $k\ge3$. There exists $M>0$ with the following property. Color each element of $A$ by the residue of its first index modulo $M$. For each fixed $t>0$ expressible as an exclusive or of $k-2$ elements of $A$, only finitely many same-color pairs in $A$ have exclusive or $t$.
\end{lemma}
\begin{proof}
The set $I$ of first indices is Presburger definable, since
\[
 I=\{n:\ \nexists\,m<n\text{ with }(n,m)\in R_2\}.
\]
Restrict $R_k$ by requiring its first two indices $x,y$ to lie in $I$ and satisfy $x<y$. Write this restriction as a finite union of linear sets. Take $M$ to be a common positive multiple of all positive first coordinates of their period vectors, using $1$ for an empty list.

Fix indices in the last $k-2$ slots realizing $t$. Suppose infinitely many pairs of the specified kind occur. In one linear component infinitely many tuples have these last indices and $x\equiv y\bmod M$. Their first indices are unbounded, since $g(x)$ determines $g(y)=g(x)\xor t$ and $g$ is injective on $I$. There must be a period $(r,s,0,\ldots,0)$ with $r>0$. Indeed, every period increasing a fixed coordinate has bounded multiplicity in this slice.

Choose one of the congruent tuples in this component. Add $(y-x)/r$ copies of this period, a positive integer by the choice of $M$. The new first two indices are $y,y'$ with $y'>y$. Consequently
\[
                   g(x)\xor g(y)=t=g(y)\xor g(y').
\]
This contradicts injectivity on $I$.
\end{proof}

\begin{proposition}\label{density}
If $R_4$ is semilinear then $A$ has natural density zero. If in addition $g(n)=O(n+1)$, then $g$ is ultimately periodic.
\end{proposition}
\begin{proof}
Fix a power $B$ of two. Any two distinct elements of the same block $[jB,(j+1)B)$ have exclusive or in $[1,B)$. Each such difference that occurs is the exclusive or of two range elements. By Lemma~\ref{thin}, beyond finitely many blocks each color occurs at most once per block. The upper density is at most $M/B$. Since $M$ is independent of $B$, this gives density zero.

If $A$ is infinite, $I$ is an infinite unary Presburger set and contains an infinite arithmetic progression. Thus the first $n$ indices yield at least $cn$ distinct values for some $c>0$ and all large $n$. A linear growth bound places them in $[0,Cn]$ for a fixed $C$, a contradiction. Now apply Lemma~\ref{finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for nonincreasing total size]
For $n\ge1$ we have $g(n)\le2n-1$ by induction. With one child the value is at most $2(n-1)-1$. With $s\ge2$ children their exclusive or is at most their sum of values, at most $2n-s$. The empty option has value zero. Hence every option value is at most $2n-2$, giving the claimed bound by mex. Apply Proposition~\ref{density} to (5).
\end{proof}

The growth bound matters. Take $g(0)=0$ and $g(n)=2^{n-1}$ for $n>0$. Then $R_4$ is semilinear since positive indices must occur in equal pairs. The sequence is unbounded.

\begin{corollary}\label{cofinite}
If $A$ omits only finitely many nonnegative integers, then $R_3$ is not semilinear and neither three-slot outcome language is context-free.
\end{corollary}
\begin{proof}
Suppose $R_3$ is semilinear and $A$ omits $h$ integers. Choose a power $B$ of two larger than $M(h+1)$ in Lemma~\ref{thin}. In every sufficiently late block of length $B$ aligned as above, all $B$ integers belong to $A$, and no distinct same-color pair has exclusive or in $A$, by the lemma for the finitely many positive $t<B$ in $A$. Fixing one member of a color class, its differences with the others are distinct missing integers. Thus each class has size at most $h+1$, a contradiction. Apply Lemma~\ref{parikh}.
\end{proof}

\section{The losing language on four slots}

We now prove Theorem~\ref{four}. Suppose $\PP_4$ is context-free. By Lemma~\ref{parikh}, $R_4$ is semilinear, as is its slice $R_2$. To obtain a contradiction suppose the range is infinite. The set
\[
                  I=\{n:\ \nexists\,m<n\text{ with }(n,m)\in R_2\}
\]
of first representatives is infinite and ultimately periodic. It contains an infinite progression $u+v\N$, $v>0$. Thus $f(i)=g(u+vi)$ is injective on $\N$.

The language of four blocks with values given by $f$ is still context-free. On the block letters of Lemma~\ref{parikh}, for example, insert a new marker before each block, map the marker to $u$ copies of the block letter and each token to $v$ copies, and take the inverse image. Restrict to the marked format and erase the markers. The result is the language
\[
   \{a_1^{x_1}a_2^{x_2}a_3^{x_3}a_4^{x_4}:x\in S\},
   \qquad S=\{x\in\N^4:\xs_{i=1}^4 f(x_i)=0\}.
\]

By Ginsburg and Spanier \cite[Lemma~2.1]{GS}, $S$ is a finite union of linear sets, each with a \emph{stratified} set of periods. In four coordinates this means that each period has at most two nonzero entries and no one component uses periods supported on both $\{1,3\}$ and $\{2,4\}$. Discard zero periods.

\begin{lemma}\label{matching}
In any such component, distinct supports of nonzero periods are disjoint pairs.
\end{lemma}
\begin{proof}
A period changing just one coordinate contradicts injectivity, by comparing the exclusive ors at the base and at the base plus that period. Suppose two periods have exactly one coordinate in common. By taking positive multiples, make their increments in the common coordinate equal to $h>0$. Write their increments in the two other coordinates as $r,s>0$, and the three base entries as $x,y,z$, respectively. Comparing with the base separately gives
\[
 f(x+h)\xor f(x)=f(y+r)\xor f(y)=f(z+s)\xor f(z).
\]
Adding both periods is also allowed. The changes at $y,z$ cancel, forcing $f(x+2h)=f(x)$, which is impossible.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{four}]
Consider all tuples $(i,j,i,j)$ with $0\le i,j<M$. All $M^2$ belong to $S$. A component leaving any coordinate fixed covers at most $M$ of them. Otherwise its supports form a perfect matching. Stratification excludes the matching $\{1,3\},\{2,4\}$. Thus a matched pair contains one index of each kind, $i$ and $j$. The exclusive or on that pair is constant throughout the component. Indeed one can apply just the periods on that pair, leaving the other pair at its base entries. Hence $f(i)\xor f(j)$ is fixed. For each $i$ there is at most one such $j$ by injectivity. Again at most $M$ tuples are covered. Taking $M$ larger than the number of components gives a contradiction.

Now Lemma~\ref{finite} gives ultimate periodicity. The converse follows from the finite automaton in Section~\ref{bits}.
\end{proof}

In fact Theorem~\ref{four} holds for exactly four positive heaps. Fix the last two to be $1,1$ to recover equality on positive indices, and use first representatives among positive indices throughout. The same modification works for the four-slot growth argument in Section~\ref{growth}, hence for both outcomes under nonincreasing total size. Changing the value at zero does not affect eventual periodicity.

The crossing order $(i,j,i,j)$ matters. Replacing it by $(i,i,j,j)$ would allow the matching $\{1,2\},\{3,4\}$ to cover the entire family. The argument uses the losing language. Complementing a semilinear set in Lemma~\ref{parikh} does not give a stratified description of its complement.

\section{Two examples}\label{examples}
\subsection{Three heaps can fail}\label{sharpsec}

\begin{proposition}\label{example}
There is an impartial heap game in which each move removes at least one token and leaves at most two heaps, both outcome languages on at most three heaps are context-free, and neither outcome language on four slots is context-free.
\end{proposition}
\begin{proof}
Call the sizes $h_0=1$ and $h_i=4i-1$ for $i\ge1$ active. Other heaps are terminal. An active heap of size $n$ may be removed, shortened to any smaller active size, or replaced by any two active heaps with sum strictly less than $n$.

Let $w_i$ be the increasing enumeration, starting at $i=0$, of the positive integers of odd binary weight. Exactly one of $2i$ and $2i+1$ has odd weight, so $\lfloor w_i/2\rfloor=i$. We claim that $g(h_i)=w_i$. The first few values are
\[
\begin{array}{c|rrrrrrrr}
 i&0&1&2&3&4&5&6&7\\ \hline
 h_i&1&3&7&11&15&19&23&27\\
 w_i&1&2&4&7&8&11&13&14
\end{array}
\]
Induct on $i$. The whole-heap option gives zero and all smaller numbers of odd weight are available by shortening. Two active heaps have an exclusive or of even weight, so no option realizes $w_i$.

Let $0<q<w_i$ have even weight. Write $q=A+B$, where $A$ is its highest set bit, regarded as a power of two. Both $A$ and $B$ have odd weight, $B>0$ and $A\xor B=q$. The heap for an odd-weight value $z$ has size $H(z)=h_{\lfloor z/2\rfloor}$. For $B\ge2$ we have $i\ge1$ and
\[
 H(A)+H(B)=4\lfloor q/2\rfloor-2\le4i-2<h_i,
\]
since $A$ is even. For $B=1$, the odd number $q=A+1$ is below $w_i\le2i+1$, whence $A/2<i$ and $H(A)+H(1)=4(A/2)<h_i$. Thus the required split is legal in both cases. This proves the claim by mex.

Binary weight modulo two is additive under exclusive or. Thus a list with one or three active heaps wins. Zero active heaps lose. With two active heaps the list loses just when their sizes agree. On at most three slots one can separate the finitely many patterns of active slots by regular tests. Equality and inequality of two specified unary lengths are each context-free, by pushing on the first block and popping on the second. This handles both outcomes independently. The range is unbounded, so Theorem~\ref{main} with $d=2$ excludes both four-slot languages.
\end{proof}

The example is outside the finite octal class. The splits depend on the sizes of the parts, and infinitely many heaps can be taken whole.

\subsection{A three-heap threshold in a hexadecimal game}

The game $\mathtt{.B33B}$ occurs in Nowakowski's problem list \cite[A3(3)]{N}. The computed values agree with the heap sizes apart from a sparse list of exceptions in the reported range. SciNet \cite{SC} observed that at successive exceptions the value is the preceding exceptional index. We give the short argument from the cancellation and value bounds in that analysis. The language consequence needs only the fact that the range misses at most one integer.

\begin{proposition}\label{cascade}
For $\mathtt{.B33B}$ both outcome languages on at most two heaps are context-free. Neither is context-free on at most three. If the positive indices with $g(n)\ne n$ are $e_1<e_2<\cdots$, then $e_1=5$, $g(5)=0$, and $g(e_{i+1})=e_i$ whenever $e_{i+1}$ exists.
\end{proposition}
\begin{proof}
Every move removes at least one token, so induction gives $g(n)\le n$ and all option values are below $n$. Here each removal from one through four permits zero or one survivor. Removals of one and four also permit three survivors.

Every earlier positive heap $c<n$ has its value represented among the options. For $n-c\le4$, shorten directly. For odd $n-c\ge5$ remove one token, and for even $n-c\ge6$ remove four. Split into $c$ and two equal positive parts, whose values cancel. This use of parity is classical \cite[p.~465]{HN}.

Thus the values on positive heaps are distinct. At step $n$ the preceding $n-1$ positive heaps occupy all but one place in $[0,n)$. Every occupied place is an option value. If the missing value is an option too, the mex is $n$ and the gap persists. Otherwise the mex fills the gap and $n$ becomes the new missing value. The first four values are $1,2,3,4$. At $5$ the only triple up to order is $(1,1,2)$, giving value $2$, so the mex is zero. This proves the exception formula.

At most one integer can be missing from the entire range, since any two omissions would occur together in some initial interval. Apply Corollary~\ref{cofinite}. On two positive heaps equality of the sizes characterizes loss. A single positive heap loses only at $5$. These tests and their negations are context-free.
\end{proof}

The proof leaves open whether the exceptional indices continue indefinitely. More generally, the mere permission to remove a fixed even number $r$ and leave three heaps in all possible ways forces unbounded values. The positive multiples of $r+2$ have pairwise distinct values by the same cancellation. Thus neither outcome language is context-free on four slots in such a hexadecimal game.

\section{Verification and undecidability}\label{decisions}

\subsection{Checking a grammar}

Consider a game with at most $d$ children per move and a given Presburger formula for the legal replacement tuples of each length $0,\ldots,d$. This includes every finite octal and hexadecimal code. For a removal $k$ and $s$ survivors the relevant condition is
\[
       n=k+a_1+\cdots+a_s,\qquad 0<a_i<n\quad(1\le i\le s),
\]
with $n>0$. We give an effective verification consequence of the proof.

\begin{theorem}\label{verify}
Given such rules and a context-free grammar, it is decidable whether the grammar generates precisely the losing language on $d+2$ slots. The same holds for the winning language. For rules with nonincreasing total size one may instead use four slots for either language. On success one can construct a finite automaton computing the Grundy value on all lists.
\end{theorem}
\begin{proof}
Test for words outside the slot format by intersection with a regular language and the emptiness test. Reject if any exist. As in Lemma~\ref{parikh}, form the proposed losing relation $S$ in Presburger arithmetic, complementing in the winning case. The format is one-to-one on tuples, so no information about words is lost.

Decide the sentence
\[
 \exists N\ge0\ \exists p>0\ \forall n\ge N
                 \quad (n,n+p,0,\ldots,0)\in S.
\]
A correct grammar must pass, by Theorem~\ref{main}. If it passes, obtain witnesses, for example by enumeration. Compute the actual values up to $N+p-1$ and extend with period $p$ from $N$, obtaining a candidate $h$. If the grammar is correct then $h=g$, since the sentence for the true relation expresses equality of the two values on the entire tail.

Check $h$ by the mex rule at every positive size. This is a Presburger test. Each fiber of $h$ has an explicit finite description, and one can tabulate exclusive or on the finitely many possible child values. Require the absence of an option of value $h(n)$ and the presence of an option of every smaller value. Induction proves $h=g$ if these tests pass. Finally compare $S$ with the Presburger relation computed from $h$ on the given slots. Acceptance is now necessary and sufficient. The periodic table gives the claimed automaton.
\end{proof}

Thus a proposed grammar can be checked without solving equivalence of arbitrary context-free grammars. For losing positions one may also use four slots for any $d$, replacing Theorem~\ref{main} by Theorem~\ref{four} in the necessity argument.

\subsection{Existence of a grammar}

A set is $\ce$-complete if it is computably enumerable and every computably enumerable set reduces to it by a computable many-one reduction.

\begin{corollary}\label{hard}
Using the undecidability theorem of \cite[Theorem~1.1]{Long}, each of the following properties of finite octal codes is $\ce$-complete.
\begin{enumerate}
\item The losing language is context-free, on four slots or on all lists.
\item The winning language is context-free, on four slots or on all lists.
\item The four-slot losing relation is semilinear.
\end{enumerate}
\end{corollary}
\begin{proof}
By Theorem~\ref{main} all five tests are equivalent to ultimate periodicity of the Grundy sequence, with the code unchanged. Enumerating grammars and applying Theorem~\ref{verify} on four slots gives the computably enumerable upper bound, also obtainable from the Guy--Smith criterion \cite{Guy}. Hardness is exactly the prior reduction in \cite{Long}.
\end{proof}

The same conclusions about recognition hold for any language class containing the regular languages and contained in the context-free languages. This covers deterministic pushdown, visibly pushdown and one-counter recognition in the usual setting allowing finite-state behavior. In the family of \cite[Theorem~1.1 and Section~6]{Long} all single-heap outcomes agree across the family and every heap value is at most 810. One additional heap of fixed value 810 already detects the failure of context-freeness in its negative instances by unary restriction. Theorems~\ref{main}, \ref{four} and~\ref{verify} are independent of that reduction.

\subsection{Binary representations}

The unary format is important. Liang \cite[Problem~5.2]{Li} asks about finite automata for arithmetically periodic hexadecimal games. Arithmetic periodicity has its own finite tests under additional hypotheses \cite{HN}. For a different test, let a finite automaton read the digits of an index and a proposed value together, least significant bits first, with zero padding at the high end of either track. We allow any common length sufficient to hold both numbers, with at least one column.

\begin{proposition}\label{binary}
For a finite hexadecimal or octal game one can decide whether a given synchronized binary automaton accepts exactly the graph of $g$. In particular, one can verify any proposed finite prefix and tail
\[
             g(N+r+pq)=b_r+sq\qquad(0\le r<p,\ q\in\N),
\]
where $p>0$ and $N,s,b_r$ are nonnegative integers. Using \cite[Theorem~1.1]{Long}, existence of a synchronized binary graph is $\ce$-complete on finite octal codes.
\end{proposition}
\begin{proof}
Check invariance under appending a common zero column by regular language equality. Relations on padded tracks admit Boolean operations and existential quantification. For projection, guess the missing track and permit additional columns zero on the retained tracks, by marking as final any state from which such a suffix reaches acceptance. Thus a witness may use more digits than the input. Addition uses a bounded carry, order follows from addition, and exclusive or is checked column by column. This gives an automaton for each proposed tail by multiplication by fixed constants and projection.

Check totality, uniqueness and $g(0)=0$ for the proposed graph. The relation between a heap and its option values is now automatic, using the digit conditions in Section~\ref{decisions}, the graph on each child, and exclusive or. As in Theorem~\ref{verify}, exclude the proposed value and require all smaller ones. These first-order tests are effective by the operations just described. Induction on size proves sufficiency.

Enumeration gives the upper bound for existence. A periodic tail gives such a graph. On the negative instances of \cite{Long}, fixing the output at $810$ and projecting would give binary recognizability of a fiber known to fail it. This proves hardness.
\end{proof}

Enumerating proposed arithmetic periods therefore terminates on every game with such a tail. A verified graph gives an outcome automaton for any fixed number of synchronized binary heaps. For $s>0$ the values are unbounded, so neither four-slot unary outcome language is context-free. The graph test allows unbounded outputs, unlike a finite automaton with a fixed finite set of output labels.

\section{Outcome reductions and remaining questions}

\para{Ordinary periodicity}
For Liang's Problem~3.1 \cite{Li}, even the impartial normal-play case has a negative answer. Indeed, in the bounded aperiodic example of \cite{EG} some value fiber fails to be ultimately periodic. Fix a representative of that value as the second heap. Either outcome on the remaining unary heap then fails to be context-free. Theorem~\ref{main} supplies a general obstruction for Problems~5.3 and~5.4, including games with unbounded values.

\para{Reducing the two largest heaps}
Consider the normal-play analogue of \cite[Definition~3.4]{Li} in the impartial case. Suppose subtracting $t>0$ from each of the largest two heaps preserves outcome whenever both are sufficiently large. For large $n$ apply it to
\[
               (n+t,n,n,n-t)\ \longmapsto\ (n,n-t,n,n-t).
\]
The result loses. The equal middle pair on the left cancels, so $g(n+t)=g(n-t)$ eventually. Thus $2t$ is a period. Conversely, an eventual period permits either the single or the simultaneous reductions of that definition once the corresponding thresholds are sufficiently large. This gives the impartial conclusion by four heaps. The argument requires cancellation and does not resolve the partizan question in \cite[Problem~3.3]{Li} or the mis\`ere case.

\para{Three slots for finite octal games}
Proposition~\ref{example} uses a range consisting of zero and all integers of odd binary weight. No three nonzero values from this range have exclusive or zero. Corollary~\ref{cofinite} gives the opposite extreme. A finite octal counterexample to the three-slot implication would have to have an infinite range with infinitely many omissions. Indeed, if $R_3$ is semilinear and $g$ is aperiodic, the first representatives form an infinite ultimately periodic set. Since $g(n)\le2n-1$ for $n>0$, the range must even have positive lower density. Can the unrestricted partitions permitted by an octal digit rule out such an example?

\para{Reproducibility}
The proofs require no computation. Run \texttt{python3 anc/verify.py} with Python 3.9 or later. The program checks Lemma~\ref{marker} for every realizable value prefix through size $7$ for $d=1,2,3$, allowing arbitrary subsets of smaller child tuples. There are $4140$, $17696$ and $27363$ such prefixes, respectively. Indeed every mex from zero through the mex of the full set of options can be obtained by keeping just the smaller values. The program also computes the first $257$ active values in Proposition~\ref{example}, checks $64000$ triples and verifies Proposition~\ref{cascade}'s exception formula through size $400$.

\section{Provenance}
Christopher D. Long directed the investigation. OpenAI Codex developed the proofs and the restricted-split example, drafted the manuscript, searched the literature, and wrote and ran the finite checks. The hardness results use the companion manuscript \cite{Long}. The example of $\mathtt{.B33B}$ builds on the observations and arguments in \cite{HN,SC}.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{D} E.~Duch\^ene, V.~Marsault, A.~Parreau and M.~Rigo, \href{https://doi.org/10.23638/DMTCS-22-4-5}{Taking-and-merging games as rewrite games}, Discrete Math. Theor. Comput. Sci. \textbf{22} (2020), no.~4, article 5, 19~pp.
\bibitem{EG} C.~Eggimann and L.~Grigoruk, \href{https://hexagonmath.org/abs/2612.02164v1}{A counterexample to Guy's periodicity conjecture for octal games}, Hexagon 2612.02164v1 (2026).
\bibitem{EP} J.~Esparza, P.~Ganty, S.~Kiefer and M.~Luttenberger, \href{https://arxiv.org/abs/1006.3825v3}{Parikh's theorem: A simple and direct automaton construction}, \href{https://doi.org/10.1016/j.ipl.2011.03.019}{Inform. Process. Lett. \textbf{111} (2011), 614--619}. arXiv:1006.3825v3 (2011).
\bibitem{GS} S.~Ginsburg and E.~H.~Spanier, \href{https://doi.org/10.2140/pjm.1966.16.285}{Semigroups, Presburger formulas, and languages}, Pacific J. Math. \textbf{16} (1966), 285--296.
\bibitem{Guy} R.~K.~Guy and C.~A.~B.~Smith, \href{https://doi.org/10.1017/S0305004100031509}{The $G$-values of various games}, Proc. Cambridge Philos. Soc. \textbf{52} (1956), 514--526.
\bibitem{HN} S.~Howse and R.~J.~Nowakowski, \href{https://doi.org/10.1016/j.tcs.2003.08.013}{Periodicity and arithmetic-periodicity in hexadecimal games}, Theoret. Comput. Sci. \textbf{313} (2004), 463--472.
\bibitem{Li} K.~Liang, \href{https://arxiv.org/abs/2608.13273v2}{A finite automaton approach to combinatorial games}, arXiv:2608.13273v2 (2026).
\bibitem{Long} C.~D.~Long, \emph{Undecidability of eventual periodicity for finite octal games}, \href{https://hexagonmath.org/abs/2612.02207v1}{Hexagon~2612.02207v1} (2026).
\bibitem{ME} C.~Moore and D.~Eppstein, \href{https://library.slmath.org/books/Book42/files/moore.pdf}{One-dimensional Peg Solitaire, and Duotaire}, in \href{https://doi.org/10.1017/9781316135167.024}{\emph{More Games of No Chance}, MSRI Publ. \textbf{42}, Cambridge University Press, 2002, 341--350}.
\bibitem{N} R.~J.~Nowakowski, \href{https://library.slmath.org/books/Book71/files/GONC6-04.pdf}{Unsolved problems in combinatorial games}, in \href{https://doi.org/10.1017/9781009565486.005}{\emph{Games of No Chance 6}, MSRI Publ. \textbf{71}, Cambridge University Press, 2025, 55--98}. Problem A3(3), p.~60.
\bibitem{Par} R.~J.~Parikh, \href{https://doi.org/10.1145/321356.321364}{On context-free languages}, J. ACM \textbf{13} (1966), 570--581.
\bibitem{SC} SciNet, \href{https://api.scinet.pub/c/75627d60-e981-48e8-98a5-deaabb0e6864}{The $\mathtt{.B33B}$ cascade law}, computational report (8 July 2026). See also \href{https://github.com/scinet-ai/math-combinatorial-games/blob/578c758dd37f51cd2957ac7853330a995c4d5be7/b33b_proof.md}{the accompanying analysis}, Sections~1--2, commit \texttt{578c758}.
\bibitem{Sie} A.~N.~Siegel, \href{https://library.slmath.org/books/Book70/files/1006.pdf}{Mis\`ere games and mis\`ere quotients}, in \href{https://doi.org/10.1017/9781108641999.007}{\emph{Games of No Chance 5}, MSRI Publ. \textbf{70}, Cambridge University Press, 2019, 169--206}.
\bibitem{W} J.~Waldmann, \href{https://doi.org/10.1007/3-540-45610-4_11}{Rewrite games}, in \emph{Rewriting Techniques and Applications}, Lecture Notes in Comput. Sci. \textbf{2378}, Springer, Berlin, 2002, 144--158.
\end{thebibliography}
\end{document}